\documentclass[11pt,a4paper]{amsart}
\usepackage{amssymb,mathtools}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\AtBeginDocument{\lefthyphenmin=2\relax\righthyphenmin=3\relax}
\hypersetup{pdftitle={When a Frame Changes a Quantum Relational Judgment},
  pdfauthor={Yutong Zhang and Yaoran Yang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\title[Frames in Quantum Relational Hoare Logic]{When a Frame Changes\\ a Quantum Relational Judgment}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address[Yutong Zhang and Yaoran Yang]{School of Mathematics, Sichuan University, Chengdu, China}
\date{}
\begin{document}
\begin{abstract}
We prove Unruh's conjecture that the frame rule fails for the
nonseparable variant of quantum relational Hoare logic. The two
programs are identity commands. For every admissible input, their
output marginals admit a coupling supported on unequal labels.
For one six-qubit input, every coupling of the same marginals that
preserves a specified assertion on the untouched registers gives
equal labels with probability one. The proof encodes a reference
across the two memories so that either reduced state determines the
logical state.
For finite-dimensional active registers, a judgment
extends to every disjoint frame exactly when a single completely positive,
trace-nonincreasing map produces the witnesses for all inputs.
For a repeated encoding of rank-one measurement outcomes, we compute
the worst-case probability of a forbidden label pair. In a sifting
step, we calculate the trace distance between the joint state of
a uniform retained symbol and its quantum reference and the ideal
product of their marginals.
\end{abstract}
\maketitle

\section{Introduction}
In a cryptographic proof, a reduction may replace a protocol step
by an ideal operation while retaining a quantum reference register.
The proof may then need a relation between the reference registers
in the two executions. A \emph{frame rule} carries such a relation
through the replacement when the frame refers only to registers
disjoint from those of the programs and their assertions. Quantum relational Hoare logic
(qRHL) was developed for comparisons of this kind in quantum and
post-quantum security proofs~\cite{unruh19,tool}.

A coupling is a joint state with prescribed marginals. In the
nonseparable variant of qRHL, each admissible input may have its own
output coupling, possibly entangled. Unruh conjectured that this
freedom makes the frame rule unsound~\cite[pp.~7, 36]{unruhfull}.
His classical example on page~36 shows how one choice of coupling
can change a correlation. To disprove the rule, we must establish
the unframed judgment for every admissible input, including
inputs correlated with the reference. On some framed input, every
coupling with the prescribed marginals must violate the postcondition
or the frame.

Theorem~\ref{thm:skip-frame} uses two identity commands. We encode
a qubit using the four BB84 states. On a normalized input each
label has probability at most one half, so a half-turn on a circle couples
the two label distributions without ever pairing equal labels.
A second encoding splits the reference between the executions.
For a maximally entangled logical input, preserving its reference
subspace forces every unequal-label block of the coupling to lie
on two distinct one-dimensional subspaces. Such a block is zero.

The same reference gives one test per classical input block for
stability under all disjoint frames (Theorem~\ref{thm:stable-cp}).
Zero violation on these tests suffices for exact validity.
For positive error budgets, Theorem~\ref{thm:cost} identifies the
worst-case cost over all framed inputs.

For a rank-one measurement with a graph of allowed label pairs,
the stability test reduces to
a transport problem on each class of proportional measurement vectors
(Section~\ref{sec:graph-test}). In the sifting example of
Section~\ref{sec-sifting}, the retained symbol is uniform, yet its
trace distance from an independent uniform symbol in the presence of
the reference is $(d-1)/(2d)$ for an alphabet of size $d$ and the
specified input. Both arguments are information-theoretic.

\section{Related work and scope of the conjecture}

\paragraph{The conjecture.}
In the full version of his POPL 2019 paper~\cite{unruh19,poplprogram},
Unruh states the conjecture immediately after the simplified frame
rule~\cite[Sec.~1.2, p.~7]{unruhfull}. The first preprint contains
the same conjecture~\cite[p.~6]{unruhfirst}. We use the numbering of
the full version, which identifies informal Definition~4 with
Definition~40 and gives the locality conditions for the rule
\cite[Sec.~5.3, p.~36]{unruhfull}.

\paragraph{Three notions of validity.}
The qRHL judgment adopted by Unruh requires separability across
the two program memories at input and output. His frame rule holds
under that semantics~\cite[Definition~35 and Lemma~45]{unruhfull}.
Definition~40 allows entangled couplings and a separate choice
of output witness for each input. Definition~41 requires a single
quantum operation to produce all the witnesses
\cite[pp.~36--37]{unruhfull}. Under Definition~40, two couplings of
the same marginals may satisfy the postcondition and the frame
separately. The framed judgment requires one coupling satisfying both.

\paragraph{Restricted frame rules.}
Barthe et al.\ express projective validity through a lifting
\cite[Sec.~7.1, Definition~7.1]{barthe20}. On identical finite-dimensional
quantum registers, including all idle registers, this gives
Definition~40 in the purely quantum case.
Indeed, an input supported in \(A\) witnesses the input lifting of
its marginals. Conversely, given such a lifting, choose its witness
as input to Definition~40. Both judgments require an output coupling
supported in \(B\). Rescaling covers arbitrary positive trace-class
inputs, with the zero input handled separately.
The frame rule of Barthe et al.\ requires separability between the
active registers of both executions and the frame
\cite[Sec.~5.4, Fig.~7]{barthe20}. Their proof of \textsc{Frame-P}
decomposes the input across this partition
\cite[Sec.~A12.13, p.~69]{barthefull}. Unruh's Definition~35
partitions the same registers by execution.
Yan, Jiang and Yu give an approximate frame rule for a one-dimensional
frame predicate \cite[pp.~512--513, Figure~9]{yan24}.
For a one-dimensional frame, every supported input factors into
an active state and the projector onto the frame line.

\paragraph{Expectation judgments.}
Li and Unruh use separable couplings in their expectation logic
and give no frame rule~\cite[Definition~3 and footnote~9]{liunruh21}.
For the bounded expectations of Barthe et al., validity with projector
predicates implies projective validity, and the converse fails
\cite[Proposition~7.1]{barthe20}. Their separating example compares a
Pauli \(X\) gate with \(\mathsf{skip}\) and uses the same Bell projector
\(P\) at both ends \cite[Section~A12.12, p.~64]{barthefull}.
This example preserves every disjoint frame in the projective
semantics. Any framed input has the form \(P\otimes\tau\), with \(\tau\)
supported in the frame. Each active marginal of \(P\) is \(I/2\), so the
two programs preserve their respective full marginals. The input itself
therefore witnesses the framed conclusion.

\paragraph{Quantitative judgments.}
For almost surely terminating programs in finite dimensions, Barthe,
Gao, Wang and Zhou translate projective judgments into equivalent
quantitative judgments~\cite[Proposition~VII.2]{barthe25}.
For a precondition \(A\) and
postcondition \(B\), the input cost is zero on states supported in \(A\)
and infinite otherwise. The cost of an output coupling \(\sigma\)
is \(\operatorname{tr}(\Pi_{B^\perp}\sigma)\), where
\(\Pi_{B^\perp}\) projects onto the orthogonal complement of \(B\).
For admissible inputs the inequality forces this cost to vanish, which
is equivalent to support in \(B\). This translation applies to the
premise and conclusion of the frame rule separately. Barthe et al.\
prove completeness for almost surely terminating quantum and
classical--quantum programs on separable Hilbert spaces with extended
assertions bounded below~\cite[Theorems~13 and~16]{barthe26}.
Completeness concerns derivability of valid judgments. The frame
rule asks whether one valid judgment entails another.

\paragraph{Channel compatibility and measurement refinement.}
Compatibility of two channels can be expressed by the existence of
a positive Choi matrix with two given partial traces
\cite[Sec.~7.1, Eqs.~(155)--(156) of the preprint]{girard}.
If one marginal of a joint measurement is a rank-one positive
operator-valued measure (POVM), the other is a classical
postprocessing of it~\cite[Theorem~1 of the preprint]{pell}.
Here the witnesses may initially depend on the input. To obtain
one Choi matrix, we have to recover both marginal constraints
after tracing out opposite halves of the reference. The label
graph imposes a further restriction on which pairs may carry mass.
For instance, two copies of the same POVM admit a joint measurement
by copying the outcome, but this construction uses diagonal pairs.

\section{The nonseparable frame conjecture}
\label{sec:nonsep-frame}

We use Definition~40 of Unruh~\cite[Sec.~5.3]{unruhfull}.
The prescribed marginals include all registers of each execution,
even those that the programs leave untouched.

\subsection{Semantics and quantifiers}
Write $L$ and $D$ for the two active memories, $Y_1,Y_2$ for the
memories mentioned by the frame, and $Z_1,Z_2$ for all other
registers, which we call spectators. We identify tensor factors by
register name. A positive
classical--quantum (cq) input has the form
\[
  \rho=\sum_a |a\rangle\langle a|\otimes\rho_a,\qquad
  \rho_a\succeq0,\qquad \sum_a\operatorname{tr}\rho_a<\infty ,
\]
where $a$ ranges over joint classical assignments and the quantum
blocks are trace class. The support of a positive operator is the
orthogonal complement of its kernel. A predicate $A$ specifies a closed subspace
$A_a$ in each block. We write $\rho\models A$ when
$\operatorname{supp}\rho_a\subseteq A_a$ for every $a$.
A local predicate depends only on the classical assignments in
its registers and extends by the full space on all other quantum
registers~\cite[Definitions~13, 14 and 18]{unruhfull}.
Write $P_A$ for its orthogonal projector, including its classical
blocks. We use $\operatorname{tr}$ for the trace and
$\operatorname{tr}_S$ for the partial trace over $S$.

Let $C$ and $F$ be completely positive, trace-nonincreasing
maps on $L$ and $D$. Locality means that the program semantics
factor as these maps tensored with the identity on the remaining
registers~\cite[Definition~10 and Lemma~11]{unruhfull}.
For a joint trace-class operator $\rho$, let $\rho_1$ and $\rho_2$ be its
reductions to $LY_1Z_1$ and $DY_2Z_2$, respectively.
For fixed programs, the judgment $\mathcal J(A,B)$ holds if
for every positive cq input $\rho\models A$ there is a positive
cq output $\sigma\models B$ such that
\begin{equation}
  \sigma_1=(C\otimes\mathrm{id}_{Y_1 Z_1})(\rho_1),
  \qquad
  \sigma_2=(F\otimes\mathrm{id}_{Y_2 Z_2})(\rho_2).
  \label{eq:whole-marginals}
\end{equation}
Both input and output may be entangled across the executions.
The two prescribed marginals must have the same trace. For normalized
inputs this requires equal termination probabilities, with no
conditioning on termination. Homogeneity lets us prove the judgment
on normalized inputs, scale each witness by the input trace and
use the zero witness for the zero input.

\paragraph{Unruh's conjecture.}
Under Definition~40, conjoining a disjoint predicate to both ends
of a valid judgment can make it invalid
\cite[Sec.~1.2, p.~7 and Sec.~5.3, p.~36]{unruhfull}.
Formally, there exist disjoint sets of registers $X,Y$, programs
and predicates $A,B$ local to $X$, and a predicate $R$ local to
$Y$, such that
\begin{equation}
  \mathcal J(A,B)
  \quad\text{holds and}\quad
  \mathcal J(A\cap R,B\cap R)
  \quad\text{fails}.
  \label{eq:nonsep-goal}
\end{equation}
Here $LD$ corresponds to the two tagged copies of the variables
called $X$ in the rule, and $Y_1Y_2$ to the copies of $Y$.
Disjointness makes $A\cap R$ the tensor product of the two subspaces
within each classical block, tensored with any spectator space.
The premise and conclusion refer to the same registers.
Writing $M(\rho,\sigma)$ for the two equalities in
\eqref{eq:whole-marginals}, we must prove both
\[
 \begin{aligned}
 &\forall\rho\models A\quad \exists\sigma\models B
       \quad M(\rho,\sigma),\\
 &\exists\rho_*\models A\cap R\quad \forall\sigma\models B\cap R
       \quad \neg M(\rho_*,\sigma).
 \end{aligned}
\]

\subsection{An encoding with injective local reductions}

For $d\geq 1$ define an isometry
$V_d\colon\mathbb C^d\to\mathbb C^d\otimes\mathbb C^d$ by
\begin{equation}
  V_d|0\rangle=|00\rangle,\qquad
  V_d|k\rangle=(|k0\rangle+|0k\rangle)/\sqrt{2}
  \quad (1\leq k<d).
  \label{eq:split-reference}
\end{equation}
Its columns are orthonormal. Put $R_d=\operatorname{im}V_d$.
The support condition $R_d$ fixes a subspace, leaving the state
inside that subspace free.

\begin{lemma}\label{lem:split-injection}
For each $d\ge1$, tracing out either output of $V_d T V_d^\dagger$
gives the same injective linear map $\Lambda_d$ on $d\times d$
matrices. The map $\mathrm{id}_E\otimes\Lambda_d$ is injective
for any auxiliary register $E$.
\end{lemma}
\begin{proof}
The two reductions agree by swap symmetry. In the decomposition
$\mathbb C|0\rangle\oplus |0\rangle^\perp$, either map is
\begin{equation}
  \Lambda_d
  \begin{pmatrix}a&b\\ c&H\end{pmatrix}
   =
  \begin{pmatrix}
    a+\operatorname{tr}(H)/2 & b/\sqrt{2}\\
    c/\sqrt{2} & H/2
  \end{pmatrix}.
  \label{eq:split-reduction}
\end{equation}
Taking the partial trace of the encoded matrix units gives
\eqref{eq:split-reduction}. Recover $H$ by doubling the lower
block, multiply both off-diagonal blocks by $\sqrt2$, and subtract
$\operatorname{tr}(H)/2$ from the top left entry to recover $a$.
For $d=1$ the map is the identity. With $E$ present, apply this
linear inversion to each matrix element on $E$. The inverse is
used only to infer equality of operators.
\end{proof}

\subsection{Six qubits and two identity commands}

Let $|0\rangle,|1\rangle$ be the standard basis of $\mathbb C^2$
and $|\pm\rangle=(|0\rangle\pm|1\rangle)/\sqrt{2}$. Take the four
BB84 vectors
\[
  (u_0,u_1,u_2,u_3)=(|0\rangle,|1\rangle,|+\rangle,|-\rangle),
  \qquad P_i=|u_i\rangle\langle u_i|.
\]
Each active memory is a pair of qubits with basis indexed by
$I=\{0,1,2,3\}$. Define
\begin{equation}
  W|\psi\rangle=\frac{1}{\sqrt{2}}
       \sum_{i\in I}|i,i\rangle\langle u_i|\psi\rangle,
  \quad A=\operatorname{im}W,\quad
  B=\operatorname{span}\{|i,j\rangle:i\ne j\}.
  \label{eq:bb84-code}
\end{equation}
Indeed $W^\dagger W=\sum_i P_i/2=I_2$, where $I_d$ denotes the
identity matrix of order $d$. The labels in \eqref{eq:bb84-code}
are quantum basis states. The programs do not measure them.

\begin{theorem}
\label{thm:skip-frame}
The nonseparable frame rule fails even for two $\mathsf{skip}$
commands. For $A,B$ in \eqref{eq:bb84-code}, the judgment
$\mathcal J(A,B)$ holds with arbitrary auxiliary registers.
With one additional qubit per side, there is a normalized input
$\rho_*\models A\cap R_2$ such that every coupling $\sigma$ of
its marginals satisfying $R_2$ obeys $\operatorname{tr}(P_B\sigma)=0$.
Thus \eqref{eq:nonsep-goal} holds.
\end{theorem}
\begin{proof}
\emph{The premise.}
Combine all inactive registers on side $s$ into $E_s=Y_s Z_s$.
Every input supported on $A$ has the form
\[
  \rho=(W\otimes I)\tau(W^\dagger\otimes I)
\]
for a positive operator $\tau$ on the logical qubit and $E_1E_2$.
This follows by compressing $\rho$ with $W^\dagger$ and using its
support. Put $t=\operatorname{tr}\tau$ and let $T$ be the logical
marginal of $\tau$. Tracing out the opposite active label eliminates all
off-diagonal label blocks. The full marginals are
\begin{align}
  \rho_1&=\sum_i |i\rangle\langle i|\otimes L_i,
   &\rho_2&=\sum_i |i\rangle\langle i|\otimes D_i,
   \label{eq:label-marginals}\\
  \operatorname{tr} L_i&=\operatorname{tr} D_i=p_i
   =\tfrac12\operatorname{tr}(P_iT),
   &0\le p_i&\le t/2,\qquad \sum_i p_i=t.
   \label{eq:label-weights}
\end{align}
Here $L_i$ and $D_i$ are the reductions to $E_1$ and $E_2$ of
$\langle u_i|\tau|u_i\rangle/2$. The bound in
\eqref{eq:label-weights} follows from $P_i\preceq I_2$ and
$\operatorname{tr}T=t$, even when the logical qubit is entangled
with $E_1E_2$.

If $t=0$ choose $\sigma=0$. Otherwise partition a circle of
circumference $t$ into consecutive half-open intervals $J_i$ of
length $p_i$. Let $h_{ij}$ be the length of the set of $s\in J_i$
with $s+t/2$ modulo $t$ in $J_j$. Translation preserves length.
The row sums and column sums are therefore $p_i$ and $p_j$.
No interval has length greater than $t/2$, so $h_{ii}=0$. Now set
\begin{equation}
  \sigma=\sum_{i,j:\,h_{ij}>0}
    h_{ij}|i,j\rangle\langle i,j|\otimes
     \frac{L_i}{p_i}\otimes\frac{D_j}{p_j}.
  \label{eq:lift-transport}
\end{equation}
All denominators are positive in the sum. The state is positive,
respects any classical blocks, and has support in $B$. Its left
marginal in block $i$ is $(\sum_j h_{ij})L_i/p_i=L_i$ whenever
$p_i>0$, and is zero when $p_i=0$. The same check gives $D_j$ on
the right. Only the conditional output in each occupied cell is
chosen as a product. The input $\tau$ was arbitrary.

\emph{Failure after framing.}
Drop $Z_1,Z_2$ for now. Define the normalized maximally entangled
vector $|\Phi_d\rangle=d^{-1/2}\sum_{k=0}^{d-1}|k,k\rangle$.
Choose the input vector
\[
  |\Psi\rangle=(W\otimes V_2)|\Phi_2\rangle
       =\tfrac12\sum_{i\in I}|i,i\rangle V_2|\overline{u_i}\rangle,
\]
where the bar denotes complex conjugation in the computational basis.
Then $\rho_*=|\Psi\rangle\langle\Psi|$ satisfies $A\cap R_2$.
Let $\sigma$ be any coupling of its two marginals satisfying $R_2$.
Define the positive operators
\[
   X_{ij}=V_2^\dagger\langle i,j|\sigma|i,j\rangle V_2.
\]
The corresponding physical diagonal blocks equal
$V_2 X_{ij}V_2^\dagger$ by the support condition. In the left
marginal, the $i$th diagonal block sums over the right label $j$.
The right marginal gives the column sum. Hence
\[
\begin{aligned}
 \Lambda_2\Bigl(\sum_j X_{ij}\Bigr)
   &=\langle i|(\rho_*)_1|i\rangle=\Lambda_2(P_i^{\mathsf T}/4),\\
 \Lambda_2\Bigl(\sum_i X_{ij}\Bigr)
   &=\langle j|(\rho_*)_2|j\rangle=\Lambda_2(P_j^{\mathsf T}/4).
\end{aligned}
\]
Off-diagonal coherences between label pairs do not contribute to
these blocks. By Lemma~\ref{lem:split-injection},
\begin{equation}
  \sum_j X_{ij}=P_i^{\mathsf T}/4,\qquad
  \sum_i X_{ij}=P_j^{\mathsf T}/4 .
  \label{eq:bb84-rows}
\end{equation}
If $0\le X\le H$, any $v$ in the kernel of $H$ has
$\|X^{1/2}v\|^2\le\langle v|H|v\rangle=0$. Thus
$\operatorname{supp}X\subseteq\operatorname{supp}H$.
Every $X_{ij}$ is bounded by its row sum and its column sum. For
$i\ne j$ their one-dimensional supports have zero intersection.
Hence $X_{ij}=0$ whenever $i\ne j$, and
\[
 \operatorname{tr}(P_B\sigma)
     =\sum_{i\ne j}\operatorname{tr}X_{ij}=0 .
\]
The input $\rho_*$ itself is a coupling with the required marginals
and frame. A witness for $B\cap R_2$ would have trace one and
$\operatorname{tr}(P_B\sigma)=1$, a contradiction.

Extra spectators can be initialized in a product state and traced
out of any purported witness, reducing it to the same impossible
six-qubit witness. Both commands are local to the stated active
registers and the two frame qubits are disjoint from them. Together
with the all-input construction, this proves the asserted failure
of the implication in \cite[Sec.~5.3]{unruhfull} and hence the
conjecture in its Section~1.2.
\end{proof}

\begin{remark}
Here $A\perp B$. Running the two identity commands jointly leaves
the input in $A$. The unframed judgment holds because it prescribes
the two output marginals and allows us to choose their coupling.
\end{remark}

\section{Stability under all disjoint frames}
\label{sec:stable-cp}

Fix finite-dimensional active cq memories with finitely many
classical assignments. We now ask when the same judgment holds
after adding \emph{any} disjoint frame, allowing auxiliary registers
of arbitrary dimension. Theorem~\ref{thm:skip-frame} used a single
fixed choice of registers.

For a joint classical input $a=(a_1,a_2)$, let $d_a=\dim A_a$.
Omit zero-dimensional blocks. For each remaining $a$ fix an isometry
$U_a$ from $\mathbb C^{d_a}$ onto $A_a$ and let
\[
\begin{gathered}
  \iota_a(T)=|a\rangle\langle a|\otimes U_a T U_a^\dagger,\\
  L_a(T)=C(\operatorname{tr}_D\iota_a(T)),\qquad
  D_a(T)=F(\operatorname{tr}_L\iota_a(T)).
\end{gathered}
\]
The maps $L_a,D_a$ include the classical input labels and take values
on the respective full active output memories. Let $P_B$
denote the orthogonal projector onto the direct sum of the
postcondition blocks, with their classical labels.

\begin{definition}
A judgment is \emph{stable under disjoint frames} if for every
choice of $Y_1,Y_2,Z_1,Z_2$ and every local $R$ on $Y_1Y_2$,
$\mathcal J(A\cap R,B\cap R)$ holds with
\eqref{eq:whole-marginals}. This includes trivial frames.
A \emph{local uniform witness} is a single completely positive,
trace-nonincreasing cq map $\mathcal E$ on the joint active memory
such that for every positive active input supported in $A$, its
output is supported in $B$ with the two prescribed active
marginals. This is the uniform condition of
\cite[Definition~41]{unruhfull} on the active signature.
\end{definition}

For a linear map $\mathcal M$ on $d$-dimensional input matrices, use
the unnormalized Choi matrix with the reference last,
\[
  J(\mathcal M)=
    \sum_{k,l=0}^{d-1}\mathcal M(|k\rangle\langle l|)
          \otimes |k\rangle\langle l|.
\]
Thus $J(\mathcal M)/d$ is its output on one half of
$|\Phi_d\rangle\langle\Phi_d|$.

\begin{theorem}
\label{thm:stable-cp}
The following conditions are equivalent.
\begin{enumerate}
\item The judgment is stable under disjoint frames.
\item For each assignment $a$ with $d_a>0$, the input
\[
  \rho^{(a)}=(\iota_a\otimes\mathcal V_{d_a})
       (|\Phi_{d_a}\rangle\langle\Phi_{d_a}|),
  \qquad \mathcal V_d(T)=V_d T V_d^\dagger
\]
admits a coupling as in \eqref{eq:whole-marginals} satisfying
$B\cap R_{d_a}$. The test uses no $Z$ registers.
\item For each $a$ with $d_a>0$ there is a positive semidefinite
operator $J_a$ on $LD\otimes\mathbb C^{d_a}$, block diagonal
in the classical output labels, such that
\begin{align}
  (P_B\otimes I_{d_a})J_a(P_B\otimes I_{d_a})&=J_a,
     \label{eq:choi-support}\\
  \operatorname{tr}_D J_a=J(L_a),\qquad
  \operatorname{tr}_L J_a&=J(D_a).
     \label{eq:choi-marginals}
\end{align}
\item A local uniform witness exists.
\end{enumerate}
If some $d_a>0$, each side of the frame in condition 2 needs at
most $\max_a d_a$ dimensions.
\end{theorem}

\begin{proof}
Condition 1 implies condition 2 since $\rho^{(a)}$ is supported in
$A\cap R_{d_a}$. For $2\Rightarrow 3$, put $d=d_a$ and take a
witness $\sigma^{(a)}$ for the test. Define
\[
  J_a=d(I_{LD}\otimes V_d^\dagger)
             \sigma^{(a)}(I_{LD}\otimes V_d).
\]
This preserves positivity and the classical block structure.
Support in $R_d$ gives
$\sigma^{(a)}=(\mathrm{id}_{LD}\otimes\mathcal V_d)(J_a)/d$,
and support in $B$ yields \eqref{eq:choi-support}. The left
marginal equation for the test, multiplied by $d$, now reads
\[
   (\mathrm{id}_L\otimes\Lambda_d)(\operatorname{tr}_D J_a)
      =(\mathrm{id}_L\otimes\Lambda_d)(J(L_a)).
\]
Indeed, on each matrix unit of the logical input, discarding the
right active memory and applying $C$ gives $L_a$ on that unit. On
its paired reference matrix unit, discarding the right frame gives
$\Lambda_d$. Lemma~\ref{lem:split-injection} removes this reduction.
The right marginal works identically with $D_a$. This proves
\eqref{eq:choi-marginals}.

For $3\Rightarrow 4$, decompose each positive block of $J_a$ as a
sum of outer products. Write the resulting vectors as
$w_r=\sum_k K_r|k\rangle\otimes |k\rangle$, defining linear maps
$K_r$ into the corresponding classical output block. Then
\[
  \mathcal E_a(T)=\sum_r K_r T K_r^\dagger
\]
is completely positive, since tensoring it with any identity retains
this form. Expanding the outer products gives
$J(\mathcal E_a)=J_a$. Each $w_r$ can be chosen in the support of
$J_a$, so each $K_r$ has image in the required subspace by
\eqref{eq:choi-support}. Comparing reference matrix units in
\eqref{eq:choi-marginals} gives identities of linear maps
\[
  \operatorname{tr}_D\circ\mathcal E_a=L_a,\qquad
  \operatorname{tr}_L\circ\mathcal E_a=D_a .
\]
In particular $\operatorname{tr}\mathcal E_a(T)
=\operatorname{tr} L_a(T)\le\operatorname{tr}T$ for $T\ge0$.

For an arbitrary active cq input with blocks $\eta_a$, define
\begin{equation}
  \mathcal E(\eta)=
       \sum_{a:\,d_a>0}\mathcal E_a(U_a^\dagger\eta_a U_a).
  \label{eq:cp-extension}
\end{equation}
Classical block selection, compression and the maps just constructed
are completely positive. The sum is trace nonincreasing since
$U_a U_a^\dagger\le I$ on each block and the blocks are disjoint.
On $A$, compression followed by the inclusion $\iota_a$ recovers
the original block with its labels, so the marginal identities sum
to the required identities on the entire active input. If every
$d_a=0$, the sum is the zero map and the only admissible input is zero.

For $4\Rightarrow 1$, set
$\sigma=(\mathcal E\otimes\mathrm{id}_{Y_1Y_2Z_1Z_2})(\rho)$
for an arbitrary admissible framed input. The two marginal
identities extend by linearity from positive inputs supported in
$A$ to their complex span. Within each $A_a$ the positive
matrices span all matrices. Write $M=H+\mathrm i K$ with
$H=(M+M^\dagger)/2$ and $K=(M-M^\dagger)/(2\mathrm i)$, and
decompose both Hermitian matrices into positive and negative parts. For a fixed
inactive classical block and any two inactive quantum basis
vectors, the corresponding matrix element of $\rho$ on the active
system belongs to this span by the support condition. Applying the
left identity to these matrix elements and tracing the right
inactive registers gives the first equality of
\eqref{eq:whole-marginals}. The second follows by tracing the left
inactive registers and applying the right identity.

The active reduction of $\sigma$ is $\mathcal E$ applied to the
active reduction of $\rho$, so it is supported in $B$. The
inactive reduction of $\sigma$ is bounded above by that of $\rho$.
Indeed, for every bounded positive inactive test operator $H$,
\[
  \operatorname{tr}((I\otimes H)\sigma)
     =\operatorname{tr}((\mathcal E^*(I)\otimes H)\rho)
     \le \operatorname{tr}((I\otimes H)\rho),
\]
where the adjoint is for the trace pairing and
$\mathcal E^*(I)\le I$ follows from trace nonincrease. Hence the
inactive reduction still satisfies $R$. A positive operator whose
reduction has support in a subspace has support in the lift of that
subspace. In fact the trace against the lifted complementary
projector vanishes, so that projector annihilates the square root
of the operator. Applying this observation twice proves support in
$B\cap R$.

For infinite-dimensional auxiliary registers, let $Q_\alpha$ project
onto finite subsets of a product basis respecting the classical labels,
ordered by inclusion. These projections converge strongly to the
identity. With $Q_\alpha$ lifted by the active identity,
$\|Q_\alpha\rho Q_\alpha-\rho\|_1\to0$. Indeed, the claim holds for
rank-one operators by strong convergence and for trace-class operators
by finite-rank approximation and $\|Q_\alpha\|\le1$.
Compression preserves $A$, so the marginal equalities apply to the
compressed inputs. Partial traces and the finitely many active
Kraus operators are continuous in trace norm, giving the equalities
for $\rho$. We used compression only for the marginals. The support
argument above applies directly to $\rho$, even if $Q_\alpha$ fails
to preserve $R$.
\end{proof}

A uniform witness for the unframed judgment on a fixed extension
also gives a local one. If $\mathcal G$ is such a witness and $\omega$
is any normalized cq state of the auxiliary registers $E$, set
\[
  \mathcal E(T)=\operatorname{tr}_E\mathcal G(T\otimes\omega).
\]
This map is completely positive and trace nonincreasing. For inputs
supported in $A$, locality of $B$ gives the output support, and
tracing out $E$ in \eqref{eq:whole-marginals} gives the two required
marginals. Conversely, the proof of $4\Rightarrow1$ extends a local
uniform witness by the identity. A single framed judgment with
input-dependent witnesses need not admit the reference tests of
condition 2 when its register dimensions are fixed.

\begin{proposition}
\label{prop:frame-dimensions}
In finite-dimensional purely quantum memories, any instance of
\eqref{eq:nonsep-goal} requires
\[
 \dim Y_1,\ \dim Y_2,\ \dim A,\ \dim R\ \ge 2 ,
\]
where $A\subseteq L\otimes D$ and $R\subseteq Y_1\otimes Y_2$
are taken before extension to other registers.
Theorem~\ref{thm:skip-frame} attains all four bounds simultaneously.
\end{proposition}
\begin{proof}
Zero-dimensional predicates in the antecedent of the framed
judgment permit only the zero input. If one frame factor is
one-dimensional, the predicate $R$ only restricts the other
side. The prescribed marginal on that side retains this support
because its program acts only on active registers. The support
observation in the preceding proof forces every coupling of that
marginal to retain $R$.

If $\dim R=1$, any framed input factors as its state on the
remaining registers times the projector onto the unit vector
spanning $R$. Apply the premise and trace the frame out of its
witness. Tensor the result with that same projector. The active
programs commute with this operation, so both entire marginal
equations hold, with any spectators retained. If $\dim A=1$, the
input factors across the active and inactive systems instead.
Obtain a witness on the normalized active projector by using the
premise with arbitrary normalized product spectators and tracing
them out. Tensor that active witness with the actual inactive
input reduction. This preserves $R$, gives $B$ and reproduces
both required marginals, even if the active witness has trace
less than one. The factorization in either case follows by
compressing a supported operator to its one-dimensional factor.
\end{proof}

\section{Exact tests for graphs of allowed output labels}
\label{sec:graph-test}

Let $m,d$ be positive integers. On each side the active register
has an orthonormal basis indexed by $I=\{1,\ldots,m\}$.
Choose nonzero vectors $v_i\in\mathbb C^d$ satisfying the Parseval identity
\[
  M_i=|v_i\rangle\langle v_i|,\qquad
  \sum_{i\in I}M_i=I_d,\qquad e_i=\|v_i\|^2 .
\]
The operators $M_i$ form a rank-one positive operator-valued
measure. Their traces obey $\sum_i e_i=d$ and $0<e_i\le1$.
A zero vector can be deleted along with its row and column since
both have zero mass. For a graph $G\subseteq I^2$ of allowed
pairs define
\begin{align*}
  W_v|\psi\rangle&=\sum_{i\in I}|i,i\rangle\langle v_i|\psi\rangle,
   & A_v&=\operatorname{im}W_v,\\
  B_G&=\operatorname{span}\{|i,j\rangle:(i,j)\in G\},
   & N(S)&=\{j:\exists i\in S,\ (i,j)\in G\}.
\end{align*}
The Parseval identity makes $W_v$ an isometry. Both programs are
$\mathsf{skip}$. Partition the indices into classes $K$ according
to equality of complex rays, so $i,j$ are in the same class exactly
when $v_i$ and $v_j$ are proportional. Write
$e(S)=\sum_{i\in S}e_i$, $M(S)=\sum_{i\in S}M_i$, and
$N_K(S)=N(S)\cap K$. For each class define its deficiency
\begin{equation}
  \Delta_K(G)=\max_{S\subseteq K}
                  \bigl(e(S)-e(N_K(S))\bigr).
  \label{eq:ray-deficiency}
\end{equation}
The empty subset makes this nonnegative.

\begin{lemma}
\label{lem:transport}
For finite left and right sets with nonnegative masses $p_i,q_j$
of equal total $t$, the minimum mass outside a given bipartite
edge set among nonnegative arrays with these row and column sums
is
\[
  \max_S\left(\sum_{i\in S}p_i-\sum_{j\in N(S)}q_j\right).
\]
\end{lemma}
\begin{proof}
Each subset of rows gives the stated lower bound since at most
the mass of its neighbors can be sent along edges. Maximize the
total sent along edges under upper bounds $p_i,q_j$ on row and
column sums. A maximum exists by compactness. Starting from all
rows with unused mass, mark every reachable vertex by following
edges forward and following edges carrying positive mass backward.
If a reachable column had unused capacity, a simple path to it
would allow a positive increase. Add mass on forward edges and
subtract it on backward edges, choosing the minimum of the
endpoint slacks and any backward edge masses. This contradicts
maximality.

Let $S$ be the marked rows. Exactly $N(S)$ are marked columns,
all of them saturated. No mass reaches those columns from
unmarked rows since a positive edge would mark its source by
backward traversal. All flow from $S$ goes to $N(S)$. Every
unmarked row is saturated. The unused mass is therefore the
displayed difference for $S$. Complete the array by taking the
outer product of the remaining row and column masses divided by
their common total if positive. Each row with unused mass belongs
to $S$ and each column with spare capacity lies outside $N(S)$,
so this step adds mass only on forbidden pairs. If the common
total is zero, the array is already complete. In either case it
attains the lower bound.
\end{proof}

\begin{theorem}
\label{thm:graph-test}
For the above family the following tests are exact.
\begin{enumerate}
\item The ordinary judgment $\mathcal J(A_v,B_G)$, even with
arbitrary spectator memories, holds if and only if
\begin{equation}
  M(S)\preceq M(N(S))\quad\text{for all } S\subseteq I .
  \label{eq:operator-hall}
\end{equation}
Here $\preceq$ denotes the positive semidefinite order.
\item Stability under disjoint frames holds if and only if
$\Delta_K(G)=0$ for every ray class $K$.
\item On the input
$(W_v\otimes V_d)|\Phi_d\rangle$ with the exact frame $R_d$,
the minimum probability of observing a label pair outside $G$
over all couplings preserving the frame and the prescribed
marginals is
\begin{equation}
  \frac{1}{d}\sum_K\Delta_K(G).
  \label{eq:optimal-failure}
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
For the ordinary judgment the computation leading to
\eqref{eq:label-marginals} now gives common label masses
$p_i=\operatorname{tr}(M_iT)$ for the logical reduction $T$.
The full marginal blocks $L_i,D_i$ are now the two reductions of
$\langle v_i|\tau|v_i\rangle$, since the normalization is included
in $v_i$. Taking traces of the diagonal label blocks of a coupling
supported in $B_G$ gives a nonnegative array supported on $G$.
Conversely, substitute any such array with the prescribed masses
into \eqref{eq:lift-transport} to recover both full marginals.
By Lemma~\ref{lem:transport}, existence
for each $T\ge0$ is equivalent to
$\operatorname{tr}((M(N(S))-M(S))T)\ge0$ for every $S$.
Every pure logical input can be used with product spectators, so
testing on its projector already yields the operator inequality.
Conversely a positive difference has nonnegative trace pairing
with every positive $T$. This proves part 1 without requiring the
array to depend linearly on $T$.

For part 3, the input vector is
\[
 (W_v\otimes V_d)|\Phi_d\rangle
   =d^{-1/2}\sum_i |i,i\rangle V_d|\overline{v_i}\rangle .
\]
Compressing the diagonal label blocks as in \eqref{eq:bb84-rows}
and applying Lemma~\ref{lem:split-injection} gives
\[
  X_{ij}\succeq 0,\qquad
  \sum_j X_{ij}=M_i^{\mathsf T}/d,\qquad
  \sum_i X_{ij}=M_j^{\mathsf T}/d .
\]
If $i$ and $j$ belong to different classes, their two support
lines intersect only at zero, forcing $X_{ij}=0$. Within a
class $K$, let $P_K$ be the unit-trace projector on its common
line. Necessarily
\[
  X_{ij}=h_{ij}P_K^{\mathsf T}/d,\qquad
  h_{ij}\ge0,\qquad
  \sum_{j\in K} h_{ij}=e_i,\quad
  \sum_{i\in K} h_{ij}=e_j .
\]
Conversely every such family of arrays yields a coupling by
taking the sum of
$|i,j\rangle\langle i,j|\otimes V_d X_{ij} V_d^\dagger$
over label pairs. It is supported in $R_d$, and tracing either
side reproduces the required marginal because that marginal is
diagonal in its active label. Lemma~\ref{lem:transport} gives
forbidden mass $\Delta_K(G)/d$ in each class. Summing over the
classes gives \eqref{eq:optimal-failure}, since $\sum_i e_i/d=1$.

If the judgment is stable, the input in part 3 must allow a
coupling with zero forbidden mass. Every deficiency must vanish.
Conversely zero deficiencies give a supported coupling in that
test. There is a single classical block, and its
precondition has dimension $d$ with isometry $W_v$. Hence this
is exactly condition 2 of Theorem~\ref{thm:stable-cp}, proving
part 2. Explicitly, for arrays supported on allowed edges in
each class, the uniform witness first compresses to the logical
input $T=W_v^\dagger\eta W_v$ and then returns
\[
  \sum_K\sum_{i,j\in K}h_{ij}\operatorname{tr}(P_KT)
                               |i,j\rangle\langle i,j|.
\]
Each summand has a Kraus operator $\sqrt{h_{ij}}|i,j\rangle
\langle u_K|$ on the logical input for any unit vector $u_K$
on the ray. The total effect is
$\sum_K e(K)P_K=I_d$, and the row and column sums reproduce
the required active marginals.
\end{proof}

\begin{corollary}
\label{cor:unequal}
Suppose $G=\{(i,j):i\ne j\}$. The ordinary test is
$\max_i e_i\le 1/2$. The stable test is
$2\max_{i\in K}e_i\le e(K)$ for every class $K$.
On the distinguished framed input, the minimum probability
of equal labels is
\begin{equation}
   \frac{1}{d}\sum_K
      \bigl(2\max_{i\in K}e_i-e(K)\bigr)_+,
      \qquad (x)_+=\max\{x,0\}.
   \label{eq:unequal-error}
\end{equation}
\end{corollary}
\begin{proof}
A singleton row $i$ has every neighbor except $i$, and any
subset of size at least two has all neighbors. Thus the only
potentially restrictive ordinary inequalities are
$2 M_i\preceq I_d$, equivalent to $2 e_i\le1$. The same
neighborhood calculation restricted to a class gives its exact
deficiency in \eqref{eq:ray-deficiency}, including singleton
classes. Apply Theorem~\ref{thm:graph-test}.
\end{proof}

If the rays are pairwise distinct, the minimum probability of equal
labels on this input is one. Repeated rays allow mass to move
between different labels on the same line. For example, duplicating
each vector and dividing both copies by $\sqrt{2}$ preserves
the Parseval identity and balances every class. Then swapping
each pair of copies passes the stable test. When $d=1$ all
rays coincide and the two tests agree. For an ordinary valid
unequal-label judgment, $d=\sum_i e_i\le m/2$, so $m\ge2d$.
For the unequal-label relation, a separation requires $d\ge2$,
so the four labels in \eqref{eq:bb84-code} attain the minimum.

For a smaller active alphabet with a different graph, take
$d=2$, $m=3$ and
\[
  v_1=|0\rangle/\sqrt{2},\qquad
  v_2=(|0\rangle+\sqrt{2}|1\rangle)/2,\qquad
  v_3=(|0\rangle-\sqrt{2}|1\rangle)/2 .
\]
The cross terms cancel and the three effects sum to $I_2$.
Forbid only $(1,1)$. The sole nontrivial ordinary inequality
is $2M_1\preceq I_2$, which holds. The rays are distinct and
only the first class has positive deficiency, equal to $1/2$.
Equation~\eqref{eq:optimal-failure} gives an optimal forbidden
probability of $1/4$ on the framed input.
\section{Worst-case violation probability}
\label{sec:quant}
For the complement of the postcondition, zero cost on the
maximally entangled input certifies exact stability by
Theorem~\ref{thm:stable-cp}. A positive cost on that input can
underestimate the worst-case violation probability.

Assume finite-dimensional purely quantum memories and trace-preserving
programs. Let $U$ be an isometry from $\mathbb C^d$ onto the nonzero
active precondition $A$, and write $\iota(T)=UTU^\dagger$. Fix an
active effect $0\le H\le I$, for example $I-P_B$. Let $\mathcal C$
consist of all completely positive maps from the logical input to
the joint active output with marginal maps
\[
 \mathcal L=C\circ\operatorname{tr}_D\circ\iota,\qquad
 \mathcal D=F\circ\operatorname{tr}_L\circ\iota .
\]
We impose no support constraint on the active output. The prescribed
marginals force every map in $\mathcal C$ to preserve trace.
The set contains $(C\otimes F)\circ\iota$ and is convex and
compact, since its Choi matrices are positive, obey closed linear
constraints and have trace $d$.

For a normalized framed input $\rho$, write $\mathcal W_R(\rho)$
for the set of couplings satisfying \eqref{eq:whole-marginals} and
the frame $R$. Applying $C\otimes F$ to the active registers and
the identity elsewhere gives such a coupling. The worst framed
cost is
\begin{equation}
  D_H=\sup_{Y_1,Y_2,Z_1,Z_2,R,\rho}
       \min_{\sigma\in\mathcal W_R(\rho)}
                \operatorname{tr}[(H\otimes I)\sigma].
  \label{eq:cost}
\end{equation}
Here the auxiliary registers have arbitrary finite dimensions,
$R$ ranges over nonzero frame subspaces, and $\rho$ ranges over
density operators supported in $A\cap R$. For each such input the
feasible set is compact, so the minimum exists.

\begin{theorem}\label{thm:cost}
The worst framed cost equals the smallest worst-input cost of one
joint channel,
\[
 D_H=\min_{\mathcal E\in\mathcal C}
             \lambda_{\max}(\mathcal E^*(H)).
\]
It suffices to take $R=R_d$ with no other spectators in
\eqref{eq:cost}, allowing the logical input to vary.
\end{theorem}
\begin{proof}
Any $\mathcal E\in\mathcal C$ acts on the input after compression
to the logical space, tensored with the identity elsewhere.
The proof of Theorem~\ref{thm:stable-cp} gives the required
marginals and frame. For a logical reduction $T$ the cost equals
$\operatorname{tr}(T\mathcal E^*(H))$. This proves the upper bound.

For the lower bound fix a positive definite density matrix $T$
and set $S=(\sqrt T)^{\mathsf T}=S^\dagger\succ0$, with transpose
in the basis defining the Choi matrix. Use the input vector
\[
 |\psi_T\rangle=(U\sqrt T\otimes V_d)\sum_k |k,k\rangle
   =(U\otimes V_d S)\sum_k |k,k\rangle .
\]
Its squared norm is $\operatorname{tr}T=1$. For any feasible coupling
$\sigma$, decode its reference by setting
$\widetilde\sigma=(I\otimes V_d^\dagger)\sigma(I\otimes V_d)$.
The marginal constraints on $\sigma$ give
\[
\begin{aligned}
 (\mathrm{id}_L\otimes\Lambda_d)(\operatorname{tr}_D\widetilde\sigma)
   &=(\mathrm{id}_L\otimes\Lambda_d)
     \bigl((I_L\otimes S)J(\mathcal L)(I_L\otimes S)\bigr),\\
 (\mathrm{id}_D\otimes\Lambda_d)(\operatorname{tr}_L\widetilde\sigma)
   &=(\mathrm{id}_D\otimes\Lambda_d)
     \bigl((I_D\otimes S)J(\mathcal D)(I_D\otimes S)\bigr).
\end{aligned}
\]
Indeed, in the expansion of $|\psi_T\rangle\langle\psi_T|$, the
reference paired with $|k\rangle\langle l|$ is
$V_d S|k\rangle\langle l|S V_d^\dagger$. Thus the conjugation by
$S$ precedes the reduction $\Lambda_d$. Cancel the reductions by
Lemma~\ref{lem:split-injection}. The positive operator
\[
 (I\otimes S^{-1})\widetilde\sigma(I\otimes S^{-1})
\]
has marginals $J(\mathcal L)$ and $J(\mathcal D)$, so it is
$J(\mathcal E)$ for some $\mathcal E\in\mathcal C$ by the
Kraus construction in Theorem~\ref{thm:stable-cp}.
Conversely, conjugating any such $J(\mathcal E)$ by $I\otimes S$
and encoding its reference with $V_d$ gives a feasible coupling.
Since $S^2=T^{\mathsf T}$, the cost is
\[
 \operatorname{tr}[(H\otimes S^2)J(\mathcal E)]
   =\operatorname{tr}[H\mathcal E(T)]
   =\operatorname{tr}[T\mathcal E^*(H)] .
\]
The minimum on this input is therefore
$f(T)=\min_{\mathcal E\in\mathcal C}\operatorname{tr}[T\mathcal E^*(H)]$.

Define $f$ by the same formula for all density matrices.
Since $0\le\mathcal E^*(H)\le I$, each objective is $1$-Lipschitz
in trace norm, uniformly in $\mathcal E$. Their minimum has the same
bound. For any density matrix $T_0$, set
$T_\epsilon=(1-\epsilon)T_0+\epsilon I/d$ with $0<\epsilon<1$.
Then $D_H\ge f(T_\epsilon)\to f(T_0)$, so $D_H\ge\max_T f(T)$.
This step uses continuity of $f$ without identifying the optimum
on a singular purification with $f(T_0)$.

To bound $\max_T f(T)$ from below, let $K=\{\mathcal E^*(H):\mathcal E\in\mathcal C\}$
and $\alpha=\min_{X\in K}\lambda_{\max}(X)$. For every $s>0$ the
compact convex set $K$ is disjoint from the closed convex set
$L_s=\{Y:Y\preceq (\alpha-s)I\}$. In the real space of Hermitian
matrices with trace inner product, take a nearest pair $X_0,Y_0$.
Such a pair exists since points in $L_s$ sufficiently far from
the bounded set $K$ may be discarded. Put $T_s=X_0-Y_0\ne0$.
Differentiating the squared distance at the nearest pair along
segments to $X\in K$ and $Y\in L_s$ gives
\[
  \operatorname{tr}(T_s(X-X_0))\ge0,\qquad
  \operatorname{tr}(T_s(Y-Y_0))\le0 .
\]
Since $\operatorname{tr}(T_s(X_0-Y_0))=\operatorname{tr}(T_s^2)>0$,
\[
 \inf_{X\in K}\operatorname{tr}(T_s X)\ge
 \sup_{Y\in L_s}\operatorname{tr}(T_s Y).
\]
A negative direction of $T_s$ would make the right side infinite
by subtracting arbitrarily large multiples of the corresponding
rank-one projector from $(\alpha-s)I$. Thus $T_s\succeq0$.
Set $\widehat T_s=T_s/\operatorname{tr}T_s$. The supremum on
$L_s$ for this normalized functional is attained at $(\alpha-s)I$,
so $D_H\ge f(\widehat T_s)\ge\alpha-s$. Letting $s\downarrow0$
gives the lower bound $\alpha$. All inputs used for this bound
have frame $R_d$ and no extra registers.
\end{proof}

\begin{corollary}\label{cor:spectral}
For the label graph of Section~\ref{sec:graph-test}, take $H=I-P_{B_G}$
and $D_G=\sum_K\Delta_K(G)P_K$, where $P_K$ projects onto the common
ray of class $K$. Then
\[
 D_H=\lambda_{\max}(D_G),\qquad
 \frac1d\sum_K\Delta_K(G)=\frac{\operatorname{tr}D_G}{d}.
\]
The second quantity is the minimum violation probability on
$(W_v\otimes V_d)|\Phi_d\rangle$.
\end{corollary}
\begin{proof}
Apply the block calculation of Theorem~\ref{thm:graph-test} to
$J(\mathcal E)/d$ for $\mathcal E\in\mathcal C$ and multiply by $d$.
The $(i,j)$ diagonal label block of $J(\mathcal E)$ is
$h_{ij}P_K^{\mathsf T}$ if $i,j\in K$ and zero if the labels lie
in different classes. The diagonal effect $H$ ignores coherences
between label pairs. Thus
\[
 \mathcal E^*(H)=
 \sum_K\left(\sum_{(i,j)\in K^2\setminus G}h_{ij}\right)P_K
 \succeq D_G .
\]
In each class choose a minimizing array from Lemma~\ref{lem:transport}.
Use the Kraus operators $\sqrt{h_{ij}}|i,j\rangle\langle u_K|$
for all positive entries, including forbidden pairs. The row and
column sums still give the prescribed marginals, and the total
effect is $I_d$. This channel attains $D_G$ in the displayed
inequality. The claims follow from Theorem~\ref{thm:cost}
and \eqref{eq:optimal-failure}.
\end{proof}

The supremum in \eqref{eq:cost} need not be attained. In the
three-label example at the end of Section~\ref{sec:graph-test},
$D_G=|0\rangle\langle0|/2$. For $0<\epsilon<1$, the encoded
purification of $\operatorname{diag}(1-\epsilon,\epsilon)$ has
minimum cost $(1-\epsilon)/2$ by the preceding proof and the
formula for $f$. An input attaining $1/2$ would need logical
reduction $|0\rangle\langle0|$, since its minimum cost is at most
$\operatorname{tr}(TD_G)$ for logical reduction $T$. Such a pure
reduction forces the active input to factor from the auxiliary
registers. The unframed judgment holds in this example, so tensoring
an ordinary witness with the actual auxiliary state gives cost zero.

\subsection{Stability of the six-qubit separation under errors}
Let $\rho_*=|\Psi\rangle\langle\Psi|$ be the six-qubit input in
Theorem~\ref{thm:skip-frame}. Let $P$ and $Q$ be the lifted projectors
onto $R_2$ and $B$, respectively. They commute because their registers
are disjoint. For any density operator $\sigma$, put
\[
 \begin{aligned}
 p&=\operatorname{tr}(PQ\sigma), &\epsilon&=1-\operatorname{tr}(P\sigma),\\
 \eta&=\|\sigma_1-(\rho_*)_1\|_1+\|\sigma_2-(\rho_*)_2\|_1 .
 \end{aligned}
\]
Here $\|X\|_1=\operatorname{tr}\sqrt{X^\dagger X}$ and
$\|X\|_\infty$ denotes the operator norm. Then
\begin{equation}
 (1-1/\sqrt 2)p\ \le\ 2\eta+8\sqrt\epsilon .
 \label{eq:robust}
\end{equation}
To prove this, set $K_i=(\Lambda_2^*)^{-1}(I-P_i^{\mathsf T})$.
By \eqref{eq:split-reduction} this inverse sends
$\left(\begin{smallmatrix}a&b\\c&h\end{smallmatrix}\right)$ to
$\left(\begin{smallmatrix}a&\sqrt2 b\\\sqrt2 c&2h-a\end{smallmatrix}\right)$.
In particular $K_0=\operatorname{diag}(0,2)$ and
$K_1=\operatorname{diag}(1,-1)$. Both $K_2$ and $K_3$ have eigenvalues
$1/2\pm1/\sqrt2$, so $\max_i\|K_i\|_\infty=2$.
Let $J$ be the sum of the left and right lifts of
$\sum_i |i\rangle\langle i|\otimes K_i$. Each local term has
zero expectation on the target marginal because
\[
 \operatorname{tr}[K_i\Lambda_2(P_i^{\mathsf T}/4)]
 =\tfrac14\operatorname{tr}[(I-P_i^{\mathsf T})P_i^{\mathsf T}]=0 .
\]
It follows that $|\operatorname{tr}(J\sigma)|\le2\eta$ and
$\|J\|_\infty\le4$. In the reference coordinates given by $V_2$,
the $(i,j)$ block of $PJP$ is $2I-P_i^{\mathsf T}-P_j^{\mathsf T}$.
It is positive semidefinite, and for $i\ne j$ its least eigenvalue is
$1-|\langle u_i,u_j\rangle|\ge1-1/\sqrt2$. Thus
$PJP\succeq(1-1/\sqrt2)PQ$. Factoring both products through
$\sqrt{\sigma}$ and applying Hilbert--Schmidt Cauchy--Schwarz gives
\[
 \|\sigma-P\sigma P\|_1\le\|(I-P)\sigma\|_1+
 \|P\sigma(I-P)\|_1\le\sqrt\epsilon+\sqrt{(1-\epsilon)\epsilon}.
\]
Consequently
\[
 \begin{aligned}
 (1-1/\sqrt2)p&\le\operatorname{tr}(JP\sigma P)\\
 &\le|\operatorname{tr}(J\sigma)|
      +\|J\|_\infty\|\sigma-P\sigma P\|_1
 \le 2\eta+8\sqrt\epsilon .
 \end{aligned}
\]

\section{Sifting in the presence of quantum side information}
\label{sec-sifting}

Consider a sifting step that keeps an outcome only in a designated
basis. We compare the retained outcome with a fresh uniform symbol.
We first minimize the probability of disagreement over couplings
that preserve the frame. We then consider one execution and compute
the trace distance of the retained symbol and its reference from
an ideal state with an independent uniform symbol.

\subsection{Programs and assertions}

Let \(d\geq 2\) and \(b\geq d\) be integers. Write
\(\mathcal K=\{0,\ldots,d-1\}\), \(\mathcal T=\{0,\ldots,b-1\}\)
and \(P_v=|v\rangle\langle v|\) for a unit vector \(v\).
Denote the standard coordinate projector \(|k\rangle\langle k|\) by \(\Pi_k\).
For each \(t\in\mathcal T\), let \((u_{t,k})_{k\in\mathcal K}\)
be an orthonormal basis of \(\mathbb C^d\). Take \(u_{0,k}=|k\rangle\)
in the computational basis \(Z\). Require only
\[
 |\langle r|u_{t,k}\rangle|^2=1/d
 \quad(t>0,\ r,k\in\mathcal K).
\]
The other bases need not be unbiased with respect to one another.
For instance, the columns with entries
\[
 \langle r|u_{t,k}\rangle
 = d^{-1/2}\exp\!\left(2\pi\mathrm{i}r
       \left(\frac{k}{d}+\frac{t-1}{d(b-1)}\right)\right)
 \quad(t>0)
\]
work in every dimension. Each basis is a Fourier basis multiplied by
a diagonal unitary. For a qubit, any choice of $b-1$ equatorial bases
works for every $b\ge2$.

For a label \(j=(t,k)\), put \(G_j=P_{u_{t,k}}/b\).
Since \(\sum_j G_j=I_d\), the repeated label encoding
\[
 W|\psi\rangle=\frac{1}{\sqrt b}\sum_{t,k}
  \langle u_{t,k}|\psi\rangle\,|t,k\rangle_{X_1}|t,k\rangle_{X_2}
\]
is an isometry. The precondition \(A=\operatorname{ran}W\) acts only
on these label registers. The left program resets its label register
to $|0,0\rangle$ and samples $i$ uniformly from $\mathcal K$,
independently of the input. The right program measures its label
register in the label basis, records $j=(t,k)$ and resets the
register to $|0,0\rangle$. Each program overwrites a classical
register of type $\mathcal T\times\mathcal K$, with $(0,i)$ on
the left and $(t,k)$ on the right. We omit the constant left tag.
The right record retains $j$ even on discarded rounds. The sifting
flag is $\mathsf{keep}$ exactly when $t=0$. The postcondition $B$ is the
classical event
\[
 t>0\quad\text{or}\quad i=k .
\]
In particular a discarded round contributes no violation, and its
probability remains in the normalization.

The frame $R=R_d$ on $Y_1Y_2$ is the image of the isometry
in \eqref{eq:split-reference}.
For any normalized input satisfying \(A\cap R\), minimize
\(\Pr[t=0,\ i\ne k]\) over output couplings with the prescribed full
marginals and support in \(R\). The maximum of this minimum over
admissible inputs is
\begin{equation}
 \varepsilon_{\mathrm{frame}}=\frac{d-1}{bd}.
 \label{eq-sifting-frame}
\end{equation}
The unframed judgment has zero violation for every input satisfying
\(A\). Thus for \(d=2\) the two values are \(1/(2b)\) and zero.

\subsection{Exact transport costs}

Fix a normalized input satisfying $A$. Let $\rho$ be its logical
state, obtained by tracing out all but the two label registers
and decoding with $W^\dagger$. The right output probabilities are
$q_j=\operatorname{tr}(G_j\rho)$.
In particular \(\sum_k q_{0,k}=1/b\) and \(q_{0,k}\leq 1/b\).
Set \(a_i=1/d-q_{0,i}\geq 0\). Define the classical transport
\[
 p_{i,(0,k)}=\mathbf 1_{\{i=k\}}q_{0,k},\qquad
 p_{i,(t,k)}=\frac{a_i q_{t,k}}{1-1/b}\quad(t>0).
\]
Its rows sum to \(1/d\), since the discarded columns have total
mass \(1-1/b\). Its columns sum to \(q_j\), since \(\sum_i a_i=1-1/b\).
For each cell of positive mass use the tensor product of the
left output conditional on \(i\) and the right output conditional
on \(j\), including all spectator registers on the respective sides.
Weighting these products by \(p_{i,j}\) gives the exact full marginals
and satisfies \(B\). A zero input has zero output, and scaling proves
the assertion for all positive trace-class inputs.
The threshold $b\ge d$ is sharp. Extend the definition of the
programs to $1\le b<d$, using only the computational basis when
$b=1$. On logical input $|k\rangle$, the retained column $(0,k)$ has
mass $1/b$. Its only allowed row is $i=k$, of capacity $1/d<1/b$.

For the framed upper bound, apply the two local programs independently
to the joint input. The resulting coupling keeps \(R\), since each
operation acts only on the active registers. The independent uniform
draw disagrees with any retained value with probability \(1-1/d\).
The keep probability is \(1/b\) for every input, proving the upper bound
in \eqref{eq-sifting-frame}.

For the matching lower bound take
$|\Psi\rangle=(W\otimes V_d)|\Phi_d\rangle$.
Initialize the classical registers at fixed values and any further
auxiliary registers in a fixed product state. Trace out only these
extra auxiliary registers at this stage, keeping both output records.

In any output coupling supported in \(R\), trace away the reset
registers and decode each classical block on \(Y_1Y_2\) with
\(V_d^\dagger\). Write \(H_{i,j}\succeq 0\) for the resulting
subnormalized operators. The actual left marginal in each row is
\(\Lambda_d(I_d/d^2)\). The actual right marginal in column \(j\) is
\(\Lambda_d(G_j^{\mathsf T}/d)\), by contracting the first half of
\(|\Phi_d\rangle\) with \(\langle u_{t,k}|/\sqrt b\).
Here transposition is in the computational basis. Injectivity gives
\[
 \sum_j H_{i,j}=I_d/d^2,\qquad
 \sum_i H_{i,j}=G_j^{\mathsf T}/d .
\]
Each column sum has rank one. Positivity therefore gives
\(H_{i,j}=\lambda_{i,j}P_{\overline{u_{t,k}}}/(bd)\), where
\(\lambda_{i,j}\geq0\) and \(\sum_i\lambda_{i,j}=1\).
Taking diagonal entry \(r\) of the row equation and multiplying by
\(bd\) yields
\[
 \frac{b}{d}
 = \lambda_{i,(0,r)}
    +\frac{1}{d}\sum_{t>0,k}\lambda_{i,(t,k)} .
\]
Only the first term on the right depends on $r$, so
$\lambda_{i,(0,r)}=s_i$ for every $r$, with $\sum_i s_i=1$.
The cell $(i,(0,k))$ has probability
$\operatorname{tr}H_{i,(0,k)}=s_i/(bd)$. Every feasible coupling
therefore has the same probability of retaining an agreeing pair,
\[
 \Pr[t=0,\ i=k]=\frac{1}{bd}\sum_k s_k=\frac{1}{bd}.
\]
Subtracting this from \(1/b\) proves \eqref{eq-sifting-frame}.
The conditional disagreement is \(1-1/d\) on this input.

\subsection{Trace distance from an independent uniform symbol}

Fix the same input $|\Psi\rangle$ and consider the right execution
alone. Condition on $t=0$ and write $K$ for the retained symbol.
The side information is $Y_2$ alone, excluding the outcome log.
The real state and the ideal state with the same reference marginal are
\[
 \omega_{K Y_2}=\frac1d\sum_{k=0}^{d-1} \Pi_k\otimes
                     \Lambda_d(\Pi_k),\qquad
 \omega^{\mathrm{ideal}}_{K Y_2}=(I_d/d)\otimes \Lambda_d(I_d/d).
\]
All blocks are diagonal. Measuring \(Y_2\) in \(Z\) with outcome \(M\)
preserves the full trace distance and yields the joint law
\[
 \Pr[K=k,M=\ell\mid t=0]
  =\frac{\mathbf 1_{\{\ell=0\}}+\mathbf 1_{\{\ell=k\}}}{2d}.
\]
Consequently \(K\) is uniform, while
\(\Pr[M=\ell\mid t=0]=\mathbf 1_{\{\ell=0\}}/2+1/(2d)\).
For each \(k\), the difference between the conditional law of \(M\)
given \(k\) and its marginal is half the difference between a point
mass at \(k\) and the uniform law. Averaging over \(k\) gives
\begin{equation}
 \begin{aligned}
 &\frac12\|\omega_{K Y_2}-\omega^{\mathrm{ideal}}_{K Y_2}\|_1\\
 &\quad= \frac12\sum_{k,\ell}
 \left|\Pr[K=k,M=\ell\mid t=0]-\frac{\Pr[M=\ell\mid t=0]}{d}\right|
 = \frac{d-1}{2d}.
 \end{aligned}
 \label{eq-sifting-distance}
\end{equation}
The event \(K=M\) alone attains this difference. Its conditional
probability is \((d+1)/(2d)\) under the test input and \(1/d\)
under the independent comparison state.
For \(d=2\) the joint table in row order \(K=0,1\) is
\(\left(\begin{smallmatrix}1/2&0\\1/4&1/4\end{smallmatrix}\right)\).
The distance is \(1/4\). If the two comparison states include an
identical discard branch flagged by a distinct symbol, the trace norm
adds over the flag blocks and the unconditional distance is
\((d-1)/(2bd)\).

The factor $1/b$ plays the role of the nonabort probability in
the secrecy criterion of Portmann and Renner
\cite[Sec.~III.B.3, Eq.~(14) of the preprint]{secrecy}.
Here the output is one sifted symbol, the side information is
$Y_2$, and the input is fixed. A final-key secrecy bound would
require the relevant public transcript and a quantifier over
all allowed adversarial strategies.

\section{Implications for security proofs}
A proof that reuses a local judgment under arbitrary disjoint
frames needs a uniform witness in finite active dimension
(Theorem~\ref{thm:stable-cp}). If a reduction keeps only one fixed
frame, it suffices to prove that particular framed judgment.
For example, the judgment of Theorem~\ref{thm:skip-frame} extends
to every one-dimensional frame by Proposition~\ref{prop:frame-dimensions},
yet it has no uniform witness. The separability requirement in
Unruh's Definition~35 excludes the use of arbitrary entangled
input witnesses.

For the label graphs of Section~\ref{sec:graph-test}, exact validity
under all disjoint frames requires every class deficiency to vanish.
For a positive error budget, the worst-case violation probability
is $\lambda_{\max}(D_G)$.
In the sifting calculation one must also specify whether the error
is conditional on retention. Increasing $b$ reduces the probability
of retention while leaving the conditional distance in
\eqref{eq-sifting-distance} unchanged.

\section{Conclusion}
For the nonseparable judgment, two identity commands admit a
coupling with unequal labels on every admissible input. On one
six-qubit input, preserving the frame forces equal labels with
probability one. The encoding behind this separation also recovers a
uniform witness whenever the judgment extends to every disjoint frame
in finite active dimension.

For $D_G\ne0$, the ratio of the worst framed cost to the minimum
cost on the encoded maximally entangled input is
\[
  \frac{d\,\lambda_{\max}(D_G)}{\operatorname{tr}D_G}\le d .
\]
In the three-label example $D_G$ has rank one, so the ratio is $d$
even though no framed input attains the supremum.

\section*{Authors' statement on the use of AI}
GPT-6.3 Astra provided the proof presented in this paper.
The authors revised and formalized the proof.
\begingroup
\raggedright
\bibliographystyle{unsrt}
\bibliography{references}
\endgroup
\end{document}